\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true, linkcolor=black, citecolor=black, urlcolor=black, hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Directly Indecomposable Nonprojective Graph Cores},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\title{Directly Indecomposable Nonprojective Graph Cores}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct arbitrarily large finite connected simple cores that
are directly indecomposable, even allowing loops in the factors, yet
admit an idempotent binary polymorphism depending on both inputs.
This refutes the connected core case of the Larose--Tardif conjecture.
For every odd $g\ge 3$, any finite simple graph of odd girth at
least $g$ occurs as an induced subgraph of such a core of odd girth
exactly $g$.

To keep both inputs essential on the core, we force retractions
to preserve vertex labels. Sending each label with a unique
survivor to that vertex gives a partial homomorphic section of
the label map. A probabilistic argument rules out such sections
on large subsets of a prescribed set of labels.

On the resulting cores every idempotent polymorphism acts as a
projection on the labels. If there are $N$ labels, then for every
$l\ge 1$ the maximum chromatic number of a simple graph on $l$-tuples
whose edge relation is primitive positively definable in the core
is $N^l$. We also show that a nonprojective prime can occur in a
core with any positive number of prime factors.
\end{abstract}

\section{Projectivity and direct products of finite graphs}

On a direct product of two graphs one can take the first coordinate
from one input and the second coordinate from another. This operation
preserves adjacency and fixes the diagonal. Conversely, if a connected
graph core admits an operation with these two properties that depends
on both inputs, must it split as a nontrivial direct product?

One might try to construct a counterexample by passing from a
product to its core. Consider the direct square of a triangle.
Its diagonal is a triangle, hence a core, and sending each pair
to the diagonal pair with the same first coordinate is a retraction.
Mixing two diagonal vertices and retracting the result always
gives back the first vertex. The second input has disappeared.

In our construction the vertices of a graph $X$ carry labels.
The operation keeps the label of its first input. When the
labels agree it returns the first vertex, and when they differ
its value depends only on the two labels. Suppose two distinct
vertices of one label survive a retraction, as does a vertex of
another label. With this last vertex as second input, the first
two give the same output, even after retraction. On the diagonal
each gives itself. Thus the second input is still essential.

Larose and Tardif~\cite[Problem~2]{LT01} asked whether every
connected nonbipartite \emph{ramified} graph without a nontrivial
product decomposition is projective, and whether all nontrivial
idempotent polymorphisms in this setting come from decompositions.
Here ramified means that the open neighborhoods of distinct vertices
are incomparable under inclusion.
Okrasa and Rz\k{a}\.zewski formulated the core case in their work on
graph homomorphisms and treewidth~\cite{OR20,OR21}. We use the
conjecture numbering of the full version of~\cite{OR21}.

Throughout, graphs are finite and undirected. They are simple except
that we allow loops in candidate factors, in projections of edge
relations and in the auxiliary graph used to test projectivity.
We write $V(Y)$ and $E(Y)$ for the vertex and edge sets of $Y$,
$|Y|$ for its order and $N_Y(v)$ for the set of neighbors of $v$.

A homomorphism is a map of vertices that preserves adjacency.
A graph is a \emph{core} if all its endomorphisms are automorphisms.
A \emph{retraction} onto an induced subgraph is a homomorphism to
that subgraph fixing it pointwise. In the \emph{direct product}
$A\times B$, adjacency means adjacency in both coordinates. A graph
is \emph{directly indecomposable} if it has no representation as such
a product with $|A|,|B|\ge 2$. We also call a directly indecomposable
graph of order at least two \emph{prime}.

A \emph{polymorphism} of arity $t$ on $Y$
is a homomorphism $f\colon Y^t\to Y$ for this product. It is
\emph{idempotent} if $f(x,\ldots,x)=x$ for all $x$. The graph is
\emph{projective} if for every $t\ge 2$ each idempotent polymorphism
is a coordinate projection.
For background on cores and operations on graph powers see~\cite{HN,LT02}.

Conjecture~1 of Okrasa and Rz\k{a}\.zewski asserts that a connected
core of order at least three is projective if and only if it is
directly indecomposable. One implication holds at every order.
Indeed, the rule
\[
  \bigl((a,b),(a',b')\bigr)\longmapsto (a,b')
\]
is an idempotent polymorphism of $A\times B$. If each factor has at
least two vertices, varying $a$ or $b'$ shows that it depends on both
inputs. Transport through a product isomorphism therefore rules out
projectivity. The following theorem disproves the converse.

\begin{theorem}\label{thm:main}
There are arbitrarily large finite connected simple cores that are
directly indecomposable, even allowing loops in the factors, and admit
a binary idempotent polymorphism depending on both inputs. One such
core has at most $356{,}402{,}700{,}006$ vertices.
\end{theorem}

A simple core is ramified, since an inclusion of open neighborhoods
would permit a fold. Also, a connected bipartite graph of order at
least three retracts onto an edge. Thus our examples answer both
questions in~\cite[Problem~2]{LT01} negatively.

The \emph{odd girth} of a graph is the length of a
shortest odd cycle, with value infinity for bipartite graphs.
Even if we forbid all odd cycles up to a given length, we can still
prescribe any finite simple induced subgraph subject to this restriction.

\begin{theorem}\label{thm:odd}
For each odd $g\ge 3$ and each finite simple graph $A$ of odd girth
at least $g$, there is a core as in Theorem~\ref{thm:main}, without
the order bound, of odd girth exactly $g$ containing an induced copy of
$A$. In particular, at each such $g$ the chromatic number is unbounded.
For $g=3$ one may prescribe any finite simple induced subgraph.
\end{theorem}

A four-cycle, possibly with chords, is unavoidable. Indeed, a
square-free connected nonbipartite core is strongly projective by
Larose's theorem~\cite[Theorem~3.2]{Larose}.

How can we ensure that two vertices of one label survive? In the
proof of Theorem~\ref{thm:main} every retraction fixes a chain of
cliques pointwise. Each label class off the chain is the common
neighborhood of two chain vertices, so it maps into itself.
Since an edge joins any two classes with adjacent labels, the
classes with exactly one survivor give a partial homomorphic
section over their labels. The estimate in Section~\ref{sec:count}
lets us exclude a section over all the labels off the chain.
For prescribed odd girth, shortest odd cycles take the place of
cliques (Section~\ref{sec:odd}).

On each of our cores every idempotent polymorphism takes its output
label from one fixed input coordinate. We use this to build an edge
gadget for disequality of label vectors. With $N$ labels, the graph
it defines on $l$-tuples has chromatic number $N^l$. The action of
our binary witness within each label class gives the matching upper
bound for all such gadgets (Theorem~\ref{thm:tuples}).

We then study the operations generated by the witness and return
to products. Can one of our cores occur as a prime factor of a
larger core? Section~\ref{sec:factor} gives such products and
answers a conjecture of Ganian et al.~\cite{GHKOS}.

\section{A graph and an operation on its vertices}\label{sec:construction}

Let $[n]=\{1,\ldots,n\}$, where $n\ge 2$, and let $G$ be a simple
graph on $[n]$ containing no five-clique. We choose $G$ in
Section~\ref{sec:count}. To distinguish the labels in $[n]$,
we build a chain $D$ in which every vertex lies in a five-clique.
A homomorphism to a simple graph is injective on each clique, so
these cliques will enable us to locate the chain in every retract.
The chain will also supply a vertex of prime degree in the core.

\subsection{A chain of cliques}

The chain has $L=2n+1$ blocks. Its vertices are the distinct
\emph{tips} $a_0,\ldots,a_L$ and the vertices of pairwise disjoint
four-cliques $Q_1,\ldots,Q_L$, all disjoint from the tips. Each
vertex of $Q_j$ is adjacent to both $a_{j-1}$ and $a_j$. The edge
$a_0a_L$ closes the chain. There are no further edges. Each block
on $Q_j$ and its tips is thus a complete graph on six vertices
with the edge between the tips deleted. The resulting graph $D$
is connected and has order $5L+1=10n+6$.

Every vertex of $D$ belongs to a five-clique. A clique meeting $Q_j$
can use no other block of four and at most one of its two tips.
The only edge among tips is $a_0a_L$. Hence the clique number is five.

The closing edge makes $D$ a core. Indeed, in a proper coloring
with five colors each $Q_j$ uses four colors, forcing its two tips
to have the same color. All tips would then have the same color,
contradicting $a_0a_L$. Deleting any one vertex breaks this argument
and permits a five-coloring.

If an end tip is deleted, all remaining tips may receive color~1.
If an internal tip is deleted, we give the tips to its left color~1
and those to its right color~2. In either case each block sees at
most one tip color and has four other colors available. Finally, if
a vertex of $Q_j$ is deleted, we give the tips through $a_{j-1}$
color~1 and those from $a_j$ onward color~2. The colors $3,4,5$
suffice for the three remaining vertices of $Q_j$, and each intact
block again has four available colors.

An endomorphism missing a vertex would pull a coloring of the
corresponding deletion back to $D$. Thus every endomorphism is
surjective. A bijective endomorphism of a finite graph is an
automorphism, since it maps the finite edge set injectively into itself.

To distinguish the labels we reserve a pair of tips for each
$i\in[n]$, namely
\[
                       P_i=\{a_i,a_{n+i}\}.
\]
These pairs are disjoint and consist of internal tips. The neighbors
of $a_i$ in $D$ lie in $Q_i\cup Q_{i+1}$, and those of $a_{n+i}$ lie
in $Q_{n+i}\cup Q_{n+i+1}$. As $n\ge 2$, the two tips of $P_i$ are
nonadjacent and have no common neighbor in $D$.

\subsection{The label graph and its inverse images}

The label graph $J$ consists of the disjoint union of $G$ and
$D$ with each $i\in[n]$ joined to both tips in $P_i$. Thus
$|J|=11n+6$. Every vertex of
$D$ has at most one neighbor in $[n]$, and the two neighbors in $D$
of each $i$ are nonadjacent. A clique meeting both parts therefore has
size at most two. All five-cliques of $J$ lie in $D$, and $J$ has no
six-clique.

The graph $X$ retains an induced copy of $D$ and replaces each
$i\in[n]$ by the independent set
\[
             U_i=\{(i,s):s\in V(J)\setminus\{i\}\}.
\]
We call $U_i$ the group with label $i$. Each member of $U_i$ has
neighborhood $P_i$ in $D$.

We require adjacent vertices to have adjacent labels, with $\sim$
denoting adjacency in $J$. Suppose the first input edge joins
$(i,s)\in U_i$ to $(j,t)\in U_j$ and the second has labels
$b\sim c$ in the corresponding order. At the first end the operation
keeps $s$ if $b=i$ and writes $b$ otherwise. At the second it
keeps $t$ if $c=j$ and writes $c$ otherwise. If $b\ne i$ and
$c=j$, then $b\sim j$. If $b=i$ and $c\ne j$, then $i\sim c$.
If both entries are replaced, they satisfy $b\sim c$.
For $i\ne j$ we therefore put
\begin{equation}\label{eq:edge}
  (i,s)\sim_X(j,t)
    \quad\Longleftrightarrow\quad
  i\sim j \quad\text{and}\quad
  (s\sim j \ \text{or}\ i\sim t \ \text{or}\ s\sim t).
\end{equation}
The rule is symmetric under interchange of endpoints. The label map
$p\colon X\to J$ fixes $D$ and sends $U_i$ to $i$. It is a surjective
homomorphism. The graph $X$ is simple and connected, even for
disconnected $G$, because every group attaches to $D$.

\subsection{The operation}

We can now describe the operation. For $x,y\in V(X)$ let
\[
  F(x,y)=
  \begin{cases}
    x        & \text{if } x\in V(D),\\
    x        & \text{if } x=(i,s) \text{ and } p(y)=i,\\
    (i,p(y)) & \text{if } x=(i,s) \text{ and } p(y)\ne i.
  \end{cases}
\]
The second case avoids $(i,i)$. Thus $F(x,x)=x$ and
$p(F(x,y))=p(x)$.

\begin{lemma}\label{lem:F}
The map $F$ is a binary polymorphism of $X$.
\end{lemma}

\begin{proof}
Suppose $x\sim_X x'$ and $y\sim_X y'$. If the first edge meets $D$,
its image is an edge since $F$ fixes first arguments in $D$ and the
members of a group have the same neighbors in $D$. Otherwise let
$x=(i,s)$, $x'=(j,t)$, $b=p(y)$ and $c=p(y')$. We have $i\sim j$
and $b\sim c$.
If $b=i$ and $c=j$, the first edge is unchanged. If exactly one
entry is replaced, then for $b=i$ and $c\ne j$ the second output
is $(j,c)$ with $i\sim c$, while for $b\ne i$ and $c=j$ the first
output is $(i,b)$ with $b\sim j$. Finally, if $b\ne i$ and $c\ne j$,
the outputs are $(i,b)$ and $(j,c)$ with $b\sim c$. In each
case~\eqref{eq:edge} gives adjacency.
\end{proof}

All three alternatives in~\eqref{eq:edge} are needed even when
$G=K_2$. With $i<j$, read group edges from $U_i$ to $U_j$ and
choose tips $u\in P_i$ and $v\in P_j$. The edge with second entries
$(j,i)$ uses only the last alternative. With this edge as first
input and an edge of labels $(v,j)$ or $(i,u)$ as second input,
the output has second entries $(v,i)$ or $(j,u)$, respectively.
These use only the first or only the second alternative. To test
the last alternative, we use the edge with second entries $(v,i)$
and its reversal as inputs. The output has second entries $(j,i)$.
In each case deleting the alternative in question removes the
output edge and leaves both input edges intact.

\section{What a retraction must preserve}\label{sec:core}

The operation depends on both inputs. To see what remains of it
on a core, we first locate the chain in the image of a retraction.

Let $e$ be an endomorphism of $X$ with minimum image size, and let
$H$ be the induced subgraph on its image. The restriction of $e$ to $H$
is onto, since otherwise $e^2$ would have smaller image. It is
therefore a permutation of $V(H)$. A positive power of $e$ fixing $H$
pointwise gives a retraction $r\colon X\to H$. Composing a noninjective
endomorphism of $H$ with $r$ and the inclusion in $X$ would contradict
minimality. Thus $H$ is a core. It is simple, and it is connected since
$r$ maps paths in $X$ to walks in $H$.

\begin{lemma}\label{lem:preserve}
The retraction $r$ fixes $D$ pointwise and maps each $U_i$ into $U_i$.
In particular $p(r(x))=p(x)$ for all $x$. Every vertex in any $Q_j$
has degree five in $H$.
\end{lemma}

\begin{proof}
A homomorphism to a loopless graph is injective on each clique.
Thus $p$ sends a five-clique of $X$ to a five-clique of $J$. All such
cliques lie in $D$, and $p^{-1}(V(D))=V(D)$. It follows that $V(D)$
is precisely the union of the five-cliques of $X$. The same clique
argument applied to $r$, viewed as an endomorphism of $X$, gives
$r(V(D))\subseteq V(D)$. Since $D$ is a core, its image is all of $D$.
Hence $H$ contains $D$ and $r$ fixes it pointwise.

In $X$ the common neighbors of the two tips in $P_i$ are exactly
$U_i$. There is no such neighbor in $D$, and no other group meets
both tips because the pairs are disjoint. Fixing the tips therefore
forces $r(U_i)\subseteq U_i$. Finally, a vertex of $Q_j$ has just its
three neighbors in $Q_j$ and the two tips of the block as neighbors in
$X$. All five remain in $H$.
\end{proof}

\begin{lemma}\label{lem:prime}
The core $H$ is directly indecomposable.
\end{lemma}

\begin{proof}
We use the fact that $H$ has a vertex of degree five. Suppose
$H\cong A\times B$ with $|A|,|B|\ge 2$. If $A$ has a loop
at $a$, then $(u,v)\mapsto(a,v)$ is a noninjective endomorphism of the
product. The same argument applies to $B$. Both factors must therefore
be loopless. Each is a core, since a noninjective endomorphism of a
factor extends by the identity on the other. Projecting walks shows
that both are connected. Projecting a five-clique of $H$ gives a
five-clique in each factor, by looplessness.

Neither factor can have a leaf. In a connected graph of order at least
three the neighbor of a leaf has another neighbor. Moving the leaf to
that second neighbor and fixing all other vertices is a noninjective
endomorphism. Thus each factor has minimum degree at least two.
But the neighborhood of $(u,v)$ is $N_A(u)\times N_B(v)$, so its
degree is the product of two integers at least two. This excludes the
prime degree five in Lemma~\ref{lem:preserve}.

A loopless one-vertex factor would give an edgeless product, whereas
$H$ contains a five-clique. A one-vertex factor with a loop is the
product identity and may be removed. Any longer product with at least
two factors of order at least two can be grouped into two factors of
order at least two, already excluded above.
\end{proof}

\subsection{Sections and surviving vertices}

Every group meets the core. What would happen if each group had
exactly one surviving vertex?

For $S\subseteq[n]$ a \emph{section over $S$} is a choice of
$s_i\in V(J)\setminus\{i\}$ for $i\in S$ such that $i\mapsto(i,s_i)$
is a homomorphism from the induced graph $G[S]$ to $X$. By
\eqref{eq:edge} the exact condition for every edge $ij$ of $G[S]$ is
\begin{equation}\label{eq:test}
               s_i\sim j \quad\text{or}\quad i\sim s_j
                          \quad\text{or}\quad s_i\sim s_j.
\end{equation}
If a section exists over all of $[n]$, fixing $D$ and mapping each
group onto its chosen vertex gives a retraction. On that image the
operation $F$ followed by the retraction is the first projection,
since the image has just one vertex of each label. This happens,
for instance, in the two-group example above if each representative
has the other group's label as its second entry. Even a partial
section matters here, since the groups with a unique survivor
must together admit one.

\begin{lemma}\label{lem:survive}
Let $T\subseteq[n]$ and let $b$ be an integer with $1\le b\le |T|$.
If there is no section
over a subset of $T$ of size at least $b$, then at least $|T|-b+1$
groups indexed by $T$ meet $H$ in at least two vertices. In this
case $H$ admits a binary idempotent polymorphism depending on both inputs.
\end{lemma}

\begin{proof}
Every group meets $H$ by Lemma~\ref{lem:preserve}. Let $S$ consist of
the indices in $T$ for which exactly one vertex $(i,s_i)$ survives. For each
edge $ij$ of $G[S]$, the vertices $(i,j)$ and $(j,i)$ are adjacent in
$X$ by the last alternative of~\eqref{eq:edge}. Their images under $r$
are the two sole survivors, which must be adjacent. This gives a
section over $S$. Thus $|S|<b$, and each group indexed by
$T\setminus S$ has at least two survivors.

We can now pass the operation to $H$ by setting
\[
                         h(x,y)=r(F(x,y)).
\]
By Lemma~\ref{lem:F} it is a homomorphism $H^2\to H$, and
$h(x,x)=r(x)=x$. For $d\in V(D)$ we have $h(d,y)=d$ for every $y$,
so the first input is essential. Choose distinct survivors $x,x'$ of
the same group $U_i$ and fix $d\in V(D)$. Then
\[
                      h(x,d)=r((i,d))=h(x',d).
\]
At least one of these two values differs from its first argument.
Comparing that value with the diagonal value shows that the second
input is essential as well.
\end{proof}

A fixed column of a polymorphism need not be an endomorphism.
Applying the homomorphism property with the second input fixed
would require a loop there. Indeed, under the hypotheses of the
lemma a column of $h$ indexed by a vertex of $D$ collapses the
survivors of each group and cannot be an endomorphism of the core.
An endomorphism choosing one representative per group and fixing
$D$ would require a full section, which our choices of $G$ exclude.

\section{A finite bound excluding large sections}\label{sec:count}

To exclude large sections by a random choice of edges, we must
account for the fact that a proposed second entry may itself be a
vertex of $G$. For instance, if $s_1=2$ and $s_2=3$, then the
test~\eqref{eq:test} at $\{1,2\}$ can depend on the pair $\{1,3\}$.
Fixing the assignment alone does not separate the tests from the
edges they must cover. We first restrict the assignment to a set
of indices none of which occurs as a second entry on that set.

Fix a set of $N$ labels including $[n]$ and a subset $T\subseteq[n]$
of size $u$. In $J$ we fix all edges except those inside $T$.
Each pair inside $T$ is an edge independently with probability
$\rho$, where $0<\rho<1$. The first two factors below count the
restricted sets and the assignments of second entries outside them.
The last bounds the probability that all pairs failing~\eqref{eq:test}
are absent, for each exposure consistent with the stated bounds.

\begin{lemma}\label{lem:bound}
Let $k,w$ be positive integers with $3k\le u$, and let $d\ge 0$.
Write $\mathcal S$ for the event that some
section over a subset of $T$ has size at least $3k$. Let $\mathcal B$
be any event on which $J$ has clique number at most $w$ and each
vertex of $J$ has at most $d$ neighbors in $T$. Then
\begin{equation}\label{eq:union}
  \Pr(\mathcal S\cap\mathcal B)
  \le \binom{u}{k}(N-k)^k (1-\rho)^{k(k/(2w)-1/2-d)}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose $(s_i)_{i\in S}$ is a section with $S\subseteq T$ and
$|S|\ge 3k$. To find the required restriction, consider the simple
graph on these indices in which $i$ is joined to $s_i$ whenever
$s_i\in S$. Each index supplies at most one edge, so every induced
subgraph has at most as many edges as vertices. Successively
deleting vertices of degree at most two and coloring in reverse
order gives a three-coloring. A largest color class contains a
$k$-set $I$ with
\begin{equation}\label{eq:outside}
                         s_i\notin I\qquad(i\in I).
\end{equation}
The factor three is sharp for arbitrary assignments, as two disjoint
directed triangles on six indices show.

By~\eqref{eq:outside} we need only consider maps
$\sigma\colon I\to V(J)\setminus I$. Fix $I$ and $\sigma$ before
drawing any edges. Once we expose all random pairs except those
inside $I$, we know for each pair in $I$ whether~\eqref{eq:test}
holds. If $J[\sigma(I)]$ contains a clique of size greater
than $w$, or some proposed second entry has more than $d$ neighbors
in $I$, the joint event is impossible. For every other exposure
we bound the probability of a section without conditioning the
remaining pairs on $\mathcal B$.

How many pairs can pass the test? For the last alternative, join
two indices in $I$ if their second entries are adjacent. The
resulting graph has clique number at most $w$, since equal entries
give nonedges. It has at most $(1-1/w)k^2/2$ edges. To see this,
give each vertex unit weight and sum the products of the endpoint
weights over all edges. Whenever two nonadjacent vertices have
positive weight, we can move their combined weight to the one
with larger total neighbor weight, choosing either in a tie.
The sum cannot decrease, and the support shrinks. Eventually the
support is a clique. Its weights sum to $k$, so the sum of their
squares is at least $k^2/w$. Subtracting this sum of squares from
the square of the total weight counts each edge product twice,
giving the bound.

At most $kd$ pairs satisfy $\sigma(i)\sim j$ or $i\sim\sigma(j)$,
by counting ordered incidences into $I$ with multiplicities. The
number of pairs failing all three alternatives is therefore at least
\begin{equation}\label{eq:absent}
             \binom{k}{2}-(1-1/w)k^2/2-kd
             = k\bigl(k/(2w)-1/2-d\bigr).
\end{equation}
The assignment is a section exactly when all these failing pairs
are absent. The unexposed pairs are still independent, giving the
last factor of~\eqref{eq:union} as an upper bound. Averaging over
the exposure and summing over $I,\sigma$ proves the claim, even
for sections chosen after seeing the entire graph.
\end{proof}

We shall use the estimate with two choices of parameters. The
first gives cores of unbounded order. To improve the upper bound
for an individual example, we can afford to exclude sections only
when they cover nearly all the indices.

\begin{lemma}\label{lem:count}
For each of the following choices there is a graph $G$ on $[n]$
with no five-clique and no section on a set of size at least $3k$.
\begin{enumerate}
\item $m=2^q$, $n=m^2$, $k=n/4$, for every integer $q\ge 12$.
\item $n=180{,}000$ and $k=59{,}000$.
\end{enumerate}
\end{lemma}

\begin{proof}
In both cases we want enough edges to make large sections unlikely,
while keeping five-cliques rare and the maximum degree small enough
for~\eqref{eq:union}. In Lemma~\ref{lem:bound} we take $T=[n]$,
$N=11n+6$, $w=5$ and let $\mathcal B$ be the event that $G$ has
no five-clique and $\Delta(G)<d$. The degree condition of the lemma
also holds off the random part, since every vertex in $D$ has at
most one neighbor in $[n]$. The probability of a five-clique in
$G$ is at most
$n^5\rho^{10}/120$. For $a>1$, a vertex degree $Z$ in $G$ satisfies
$\mathbb E[a^Z]=(1+\rho(a-1))^{n-1}$, so
\[
       \Pr(\Delta(G)\ge d)\le n(1+\rho(a-1))^{n-1}a^{-d}.
\]

In the first case take $\rho=1/m$, $d=n/128$. The clique bound is
$1/120$. Taking $a=2$ and using $(1+1/m)^m\le e<4$ gives a degree
bound of $n2^{2m-n/128}\le 2^{2q-30m}<1/4$. By the count of
failing pairs in~\eqref{eq:absent}, the exponent of the last
factor in~\eqref{eq:union} is
\[
       n^2/256+n(n-320)/2560\ge n^2/256 .
\]
As $(1-1/m)^m\le e^{-1}<1/2$, we obtain
\[
   \Pr(\mathcal S\cap\mathcal B)
       \le 2^n(16n)^k\,2^{-mn/256}
       =2^{\,n(1+(4+2q)/4-2^q/256)}
       \le 2^{-8n}.
\]
The coefficient of $n$ is $-8$ at $q=12$ and decreases thereafter.

In the second case take $\rho=1/300$, $d=750$. The clique bound is
$2^5/120$. Taking $a=5/4$ gives a degree bound of
\[
        n e^{150}(5/4)^{-750}\le n e^{150-750(7/32)}
        < n e^{-14}<1/4,
\]
using $\log(1+x)\ge x-x^2/2$ for $x\ge 0$. Now
$\binom{n}{k}\le(en/k)^k<10^k$ and $10N<e^{17}$, whereas
\[
            \rho(k/10-1/2-d)>17+1/10 .
\]
Thus~\eqref{eq:union} gives $\Pr(\mathcal S\cap\mathcal B)<e^{-k/10}
<1/4$. Here $2.7<e<3$ suffices for the numerical comparisons.
In both cases $\Pr(\mathcal B^c)+\Pr(\mathcal S\cap\mathcal B)<1$.
\end{proof}

\section{The orders of the counterexamples}\label{sec:choice}

The same count that keeps the second input essential also gives
a lower bound on the order of the core. For the upper bound it
suffices to count the vertices before the retraction.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For either choice in Lemma~\ref{lem:count}, let $H$ be the connected
simple core obtained by the retraction of Section~\ref{sec:core}.
Lemmas~\ref{lem:prime} and~\ref{lem:survive}, the latter with
$T=[n]$ and $b=3k$, give direct indecomposability and the required
binary polymorphism. In every arity $t>2$ the operation
$(x_1,\ldots,x_t)\mapsto h(x_1,x_2)$ also depends on both of its
first two inputs.

Put $M=|D|=10n+6$. Each group has $11n+5$ vertices. All groups
contribute at least one vertex to $H$, and at least $n-3k+1$ of them
contribute an additional vertex. Hence
\[
       M+2n-3k+1 \le |H|\le |X|=M+n(11n+5).
\]
The first family has unbounded order. At $q=12$ we have
$m=4096$, $n=16{,}777{,}216$ and $k=4{,}194{,}304$.
The total failure probability is at most
$1/120+2^{-122856}+2^{-134217728}$.
For these parameters and those of the second case we obtain,
respectively,
\[
\begin{aligned}
      188{,}743{,}687 &\le |H_1|\le 3{,}096{,}224{,}995{,}475{,}462,\\
        1{,}983{,}007 &\le |H_2|\le 356{,}402{,}700{,}006 .
\end{aligned}
\]
\end{proof}

Finite minimization turns the two pairs $(n,k)$ giving the displayed
intervals into deterministic examples. We encode an edge set by a
bit string indexed by the pairs $(i,j)$ with $1\le i<j\le n$ in
lexicographic order, using $0$ for absence and $1$ for presence.
With $0<1$, we use the lexicographically first string for which
$G$ has no five-clique and no section on a set of size at least
$3k$. The test is finite by~\eqref{eq:test}, and Lemma~\ref{lem:count}
ensures that some string passes it.

In $D$ the tips come first in increasing index, followed by the
vertices $u_{j,1},\ldots,u_{j,4}$ of each $Q_j$ in increasing block
order. In $J$ the integers $1,\ldots,n$ precede this list for $D$.
In $X$ the list for $D$ comes first, followed by the pairs $(i,s)$
in lexicographic order using the order of $J$. Among the idempotent
endomorphisms of $X$ of minimum image size we choose the one with
lexicographically first vector of images. By the power argument in
Section~\ref{sec:core} this minimum equals the minimum over all
endomorphisms. The chosen map is $r$, its induced image is $H$,
and $r\circ F$ on $H^2$ specifies $h$.

\section{Prescribing the odd girth}\label{sec:odd}

The five-cliques that distinguish the chain also force triangles.
For larger odd girth we use shortest odd cycles instead. Splitting
at repeated vertices shows that an odd closed walk contains an odd
cycle of at most its length. Thus in a graph of odd girth $g$ every
closed walk of length $g$ is a simple cycle.

\subsection{A chain of odd cycles}

Fix an odd $g\ge 3$. To prevent cycles of length at most $g$ in
the label graph $J$ from meeting both $G$ and $D$, we space the
attachment tips farther apart. The new chain has $L=g(2n+1)$
blocks with tips $a_0,\ldots,a_L$. In block
$j$ a fresh path $Q_j$ of length $g-2$ has both endpoints adjacent
to both $a_{j-1}$ and $a_j$. Again the edge $a_0a_L$ closes the
chain to form $D$. The open chain $D^-$ has
cut vertices $a_1,\ldots,a_{L-1}$. Its only odd cycles consist of
one path $Q_j$ and one of its two tips. A cycle through the closing
edge has length at least $2L+1>g$. In particular $D$ has odd girth
$g$, and its $g$-cycles cover exactly the edges of $D^-$.

The open chain maps to $C_g$ by sending every tip to one vertex
and every path, in order, to the other $g-1$ vertices. In fact every
homomorphism $D^-\to C_g$ identifies the two tips of each block,
since both cycles must map bijectively onto $C_g$ and agree on
$Q_j$. Hence all tips have the same image.

It follows that every endomorphism of $D$ preserves the closing
edge. Indeed, it sends each $g$-cycle onto a $g$-cycle and hence
sends $D^-$ into $D^-$. If it sent the closing edge into $D^-$
as well, composition would give a homomorphism $D\to C_g$,
impossible since the end tips are adjacent. After a possible
reversal of the chain, the end tips are fixed.

Every shortest path between them in $D^-$ has length
$2L$ and passes through $a_j$ at step $2j$. Its image is again a
shortest path, so all tips are fixed. The two endpoints of $Q_j$
are precisely the common neighbors of the two tips of block $j$.
They have distinct images since they lie on a common $g$-cycle.
The image of that cycle must therefore use $Q_j$ in full. This
proves surjectivity and hence the core property.

For $i\in[n]$ the new pairs are $P_i=\{a_{gi},a_{g(n+i)}\}$.
Any two selected tips are at distance at least $2g$ in $D$, even
when using the closing edge. We now replace the five-clique exclusion
on $G$ by the condition that its odd girth be at least $g$.
For such a graph on $[n]$, form $J,X,p,F$ exactly as in
Section~\ref{sec:construction} with this new $D$ and these pairs.
A cycle of $J$ meeting both parts must traverse a path in $D$
between distinct selected tips, since each has only one neighbor
in $[n]$. Thus $J$ has odd girth $g$, as does $X$, since it
contains the chain and cycles project to closed walks of the same
length. Every $g$-cycle in $X$ projects to a $g$-cycle in $J$,
either in $D^-$ or entirely in $G$. The edges of $D^-$ therefore
form a connected component of the union of the $g$-cycles in $X$.

For the choice of $G$ below, every endomorphism of $X$ will send
$D$ into $D$. The retraction $r$ then fixes $D$ pointwise and
preserves each group by the common-neighbor argument of
Lemma~\ref{lem:preserve}. In the core $H$ the endpoints of each
$Q_j$ still have degree three. In a nontrivial factorization of
a connected nonbipartite core, both factors are loopless connected
cores and neither is bipartite by projection. Both have minimum
degree at least two by the leaf argument of Lemma~\ref{lem:prime}.
This excludes degree three, as in the low-degree criterion
of~\cite{pin}. Each block also contains a four-cycle on its two
tips and two path endpoints.

\subsection{Keeping an induced subgraph}

The prescribed graph $A$ may itself contain $g$-cycles, so cycle
lengths alone need not distinguish the chain. We include a graph
$B$ of high chromatic number to prevent an endomorphism from sending
the chain into the prescribed part.

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
We use two copies of each graph so that the second copy can supply
a section over the first. Let $B$ have girth greater than $g$ and
chromatic number greater than $|A|+1$. We justify this choice at
the end of the proof. Let $G$ be the disjoint union of two copies
each of $A$ and $B$ and a graph of girth greater than $g$ on a set
$T$ of $u$ vertices. Thus $n=u+2|A|+2|B|$. For each index $i$ in
the first copy of either graph, let $s_i$ be its counterpart in
the second. The last alternative of~\eqref{eq:edge} gives sections
on both first copies. Their images in $X$ are induced because $p$
preserves edges.

An endomorphism of $X$ sends $D^-$ into one component of the union
of the $g$-cycles. If that component is outside $D$, all image
labels of $D$ lie in a single copy of $A$. Every other vertex has
a neighbor in $D$, so its image label lies in that copy or among
the selected tips adjacent to it. Those tips form an independent
set. Composing the endomorphism with $p$ would therefore color $X$
with at most $|A|+1$ colors, one per vertex of the copy and one
for all the tips. This is impossible since $X$ contains $B$.
Hence every endomorphism preserves $D$. The retraction $r$ fixes
$D$ pointwise and respects all labels, so the two sections still
give induced copies of $A$ and $B$ in $H$.

The graph on $T$ must be dense enough to exclude large sections,
even with all of $J$ available for the second entries apart from
the forbidden diagonal. It must also be sparse enough that we can
destroy all short cycles by isolating few vertices. With $g,A,B$
fixed and $u$ tending to infinity, we choose the edges on $T$
independently with probability
\[
       \rho=\lambda/u,\qquad \lambda=(u\log u)^{1/(g+1)} .
\]
For the moment we allow short cycles. With probability tending to
one there is no five-clique in $G[T]$, since the expected number is at
most $\lambda^{10}/(120u^5)=o(1)$. The probability of maximum
degree at least $2\lambda$ in $G[T]$ is at most
$u e^\lambda 2^{-2\lambda}=o(1)$ by the degree estimate above.
On the event $\mathcal B$ that both bounds hold, $J$ has clique
number at most $w=\max\{5,|A|\}$ and every vertex has at most $2\lambda$
neighbors in $T$.

Set $k=\lceil8w\lambda^g\rceil=o(u)$ and note that $N=|J|=O_g(n)$.
Since $\rho\lambda^g=\log u$ and $\rho\lambda=o(1)$, for large $u$
we have
\[
  \rho(k/(2w)-1/2-2\lambda)\ge 3\log u .
\]
Lemma~\ref{lem:bound} gives
$\Pr(\mathcal S\cap\mathcal B)\le (uN\,u^{-3})^k=o(1)$.
Meanwhile the expected number of cycles of lengths $3$ through $g$
in $G[T]$ is at most $\sum_{\ell=3}^g\lambda^\ell\le g\lambda^g$.
By Markov's inequality, with probability at least one half there
are at most $2g\lambda^g$ such cycles. Since
$\Pr(\mathcal S)\le\Pr(\mathcal S\cap\mathcal B)+\Pr(\mathcal B^c)=o(1)$,
the probability that this cycle bound holds and no subset of $T$
of size at least $3k$ admits a section is at least
$1/2-\Pr(\mathcal S)>0$ for all sufficiently large $u$.

Choose one vertex from each short cycle and isolate the chosen
vertices in $G[T]$, keeping all labels. Now $G[T]$ has girth
greater than $g$. Edges among untouched indices are unchanged,
and deleting edges can only remove alternatives from~\eqref{eq:test},
even when a second entry is an isolated vertex. Hence there is
still no section on $3k$ untouched indices. Both the threshold
and the number of indices set aside are sublinear. Applying
Lemma~\ref{lem:survive} on the untouched set and including the
chosen indices among the exceptions gives multiple survivors
in all but $O_{g,A}(\lambda^g)$ groups indexed by $T$.
Lemma~\ref{lem:F} and the chain argument give the required core
and operation.

It remains to justify the choice of the auxiliary graph. Graphs
of girth greater than $g$ have unbounded chromatic number, as the
same random graph shows. For fixed $c\ge 2$ and $u$ vertices,
the probability of an independent set of size $s=\lceil u/(2c)\rceil$
is at most $2^u e^{-\rho\binom{s}{2}}=o(1)$. There is consequently
an outcome without such a set and with at most $2g\lambda^g$ short
cycles. Deleting one vertex per cycle leaves more than $u/2$
vertices and independence number less than $u/(2c)$, so more than
$c$ colors are required.
\end{proof}

\section{Polymorphisms and the label partition}\label{sec:labels}

Here and in Section~\ref{sec:terms}, $H$ and $h$ are the core and
operation constructed in the proofs of Theorems~\ref{thm:main}
and~\ref{thm:odd}. In particular, more than one group has multiple
survivors. We write $p$ also for its restriction to $H$.

\subsection{A single coordinate for all labels}

Our operation always takes the label of its first input. Could a
different idempotent polymorphism mix the labels themselves? We
show that on products of cliques or cycles in the chain there is
a local choice of a coordinate. Overlaps force these choices to
agree, and the pairs of tips determine the labels off the chain.

\begin{proposition}\label{prop:labels}
For every idempotent polymorphism $f\colon H^t\to H$ there is a
coordinate $i$ such that
\[
               p(f(x_1,\ldots,x_t))=p(x_i)
               \qquad\text{for all }(x_1,\ldots,x_t)\in V(H)^t .
\]
\end{proposition}

\begin{proof}
Let $B$ be $K_5$ for the first chain and $C_g$ for the second.
Deleting the closing edge leaves a graph $D^-$ built from copies
of $B$. In each block two such copies share $Q_j$ and differ only
in their tip. We shall first recover the color of the output under
a map $c\colon D^-\to B$ taking every tip to a fixed vertex $o$
and restricting to an isomorphism on each copy.

Every homomorphism $B^t\to B$ is a projection followed by an
automorphism. Indeed, its diagonal is an automorphism since $B$
is a core, so we may normalize the map to be idempotent. In $C_g$
the relation of being joined by a walk of length $g-2$ is
disequality, by taking the odd arc and backtracking as
needed~\cite[Theorem~19]{BCL}. Applying the map along simultaneous
walks preserves this relation. Thus in either case we need only
show that complete graphs on at least three vertices are projective.

By the binary test proved in Section~\ref{sec:binary}, it suffices
to check two inputs. For distinct $a,b$ the value at $(a,b)$ is
$a$ or $b$ by comparison with the diagonal. If it is $a$, comparison
with $(z,a)$ forces the value $z$ for every $z\ne a$. We thus know
one whole column of the table. Repeating the argument with each
such $z$ in place of $a$ gives every other column, hence the first
projection. The other case follows by transposing.

We may assume $t\ge 2$, since an idempotent unary operation is the
identity. Every edge of $(D^-)^t$ lies in a copy of $B$. Indeed,
in each coordinate we can choose a copy containing the corresponding
edge and align the ordered edges by automorphisms of $B$. The
image of this diagonal copy under $f$ is a five-clique or a
$g$-cycle, respectively. In the first case all five-cliques already
lie in $D^-$. In the second case the image of the entire power lies
in one component of the union of the $g$-cycles, since $(D^-)^t$
is connected by simultaneous walks in the connected nonbipartite
graph $D^-$. Idempotence fixes the diagonal values in $D^-$,
selecting that component.

It follows that $c\circ f$ is defined on $(D^-)^t$. On any product
of $t$ chosen copies it has the form $\tau(c(x_i))$ for an
automorphism $\tau$ of $B$. Replacing one copy by an intersecting
one cannot change $i$. Indeed, on the overlap we can hold the
changed coordinate at a common vertex and vary the others freely.
The restriction is constant if the changed coordinate was selected
and otherwise reveals the selected coordinate. The copies form a
connected family under intersection, so $i$ is the same throughout.

Now keep the selected copy fixed and move the others to it through
intersecting copies. At each step the selected coordinate still
ranges over its whole copy on the overlap. Thus the overlap
determines the automorphism $\tau$ as well. Once all copies agree,
idempotence on the diagonal makes this automorphism the identity.

We next recover the vertex from its color. Fix an edge $ab$ inside
$Q_j$ and alternate $a,b$ in coordinate $i$. The output always has
a color different from $o$, so it cannot move between blocks.
Starting at the constant tuple $a$, we can end at any tuple of
$(D^-)^t$ with $i$th entry $a$, since in the connected nonbipartite
graph $D^-$ all other entries can follow walks of a common even
length to prescribed destinations. The output starts in the same
block by idempotence, so it ends in $Q_j$ and equals $a$ by its
color. This covers every vertex of every $Q_j$.

For an internal tip we may compare with its neighbors in both
incident blocks, choosing neighbors freely in the other coordinates.
Only the tip itself has all the required adjacencies. At an end
the same argument leaves a choice between the two tips of the
block. Pairing a tuple with $i$th entry $a_0$ with a neighboring
tuple having $i$th entry $a_L$ forces both end tips, since the
closing edge is the only edge between tips.

Finally each vertex of $H$ has a neighbor in $D$. Thus $f(x)$
must be adjacent to every neighbor of $x_i$ in $D$, by comparison
with tuples in $D^t$. For $x_i\in U_j$ this forces membership in
$U_j$ by the pair $P_j$. For $x_i\in D$ the output belongs to $D$,
since $x_i$ has a nontip neighbor in $D$. It must equal $x_i$,
since a distinct vertex of $D$ with all these neighbors would
give a proper retraction of $D$.
\end{proof}

\subsection{Disequality of labels and graphs on tuples}

A relation is \emph{primitive positively definable} if it can be
defined using adjacency, equality, conjunction and existential
quantification. Every polymorphism preserves such a relation, by
acting on the witnesses as well as the free variables. Baril,
Couceiro and Lagerkvist~\cite[Corollary~17]{BCL} characterize
projective cores of order at least three by definability of
disequality. Here the failure of definability is explicit. For
distinct survivors $x,x'$ in $U_i$ and distinct survivors $y,y'$
in $U_j$ with $i\ne j$ we have
$h(x,y)=r((i,j))=h(x',y')$.

What if we ask only that the labels be different? Write $N=|J|$
and, for $l\ge 1$, let $p_l$ apply $p$ coordinatewise to
$l$-tuples. A binary relation on tuples has arity $2l$ on $H$.
A clique is a set in which every ordered pair of distinct members
belongs to the relation.

Okrasa and Rz\k{a}\.zewski~\cite[Lemma~17 and Proposition~19]{OR21}
show that a connected core of order at least three admits an edge
gadget for vertex disequality if and only if it is projective.
On our nonprojective cores the analogue for $l=1$ tests disequality
of labels. One vertex of each label gives a clique of size $N$,
the maximum for any irreflexive relation defined by a gadget with
one vertex per terminal. With $l$ vertices per terminal the maximum
is $N^l$, also the largest chromatic number of a simple graph so defined.

\begin{theorem}\label{thm:tuples}
For every $l\ge 1$ the following hold, with or without named vertices.
\begin{enumerate}
\item The fibers of $p_l$ form the finest partition of $V(H)^l$
for which disequality of parts is primitive positively definable.
\item The largest clique size among irreflexive primitive positively
definable binary relations on $V(H)^l$ is $N^l$. Every clique of
that size meets each fiber of $p_l$ exactly once. Among simple
graphs on these tuples with primitive positively definable edge
relation, the maximum chromatic number is also $N^l$. Every graph
attaining it is properly colored by $p_l$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first show that disequality of label vectors is definable
without naming any vertices. Automorphisms preserve the partition
into labels, since $D$ is invariant and off $D$ the groups are
distinguished by their neighborhoods in $D$. As the diagonal of
a polymorphism is an automorphism of the core, postcomposition
with its inverse makes the polymorphism idempotent. By
Proposition~\ref{prop:labels} every polymorphism therefore preserves
\[
                 R_l=\{(x,y):p_l(x)\ne p_l(y)\}.
\]
Indeed, the same input coordinate is selected at all $l$ positions.

To obtain a definition of $R_l$ without constants, arrange its
pairs as the columns of an array with $2l$ rows and $s=|R_l|$
columns. The rows are distinct. A column consisting of two constant
tuples with different labels separates every row in the first half
from every row in the second. Within either half, any two positions
are separated in some column because every tuple occurs on either
side.

Each row is a vertex of $H^s$. With one variable per vertex of
this power, we impose adjacency on every edge and quantify all
variables except those corresponding to the rows. Every solution
is a polymorphism, so its values on the rows give a pair in $R_l$.
Conversely the projections realize every listed pair. In particular,
a transversal of the fibers is a clique of size $N^l$.

For the converse bounds we use only preservation by $h$, which
holds even with named vertices by idempotence. Write $h$ also for
its coordinatewise action. Fix a vector of labels $a$ and let
$E_a=p_l^{-1}(a)$. Call $y$ external to $a$ if $p_l(y)$ differs
from $a$ in \emph{every} position. For such $y$ the value
\[
                  z_a(y)=h(x,y)\qquad (x\in E_a)
\]
is independent of $x$ and lies in $E_a$. As the external tuple
varies, these values cover $E_a$. Indeed, in a position where we
want a survivor $(i,s)$, a second input of label $s$ suffices,
since $r$ fixes $(i,s)$. On a singleton from $D$ any different
label works. We may make the choices independently.

Let $\alpha$ record the parts of a partition as in part~1.
Suppose $E_a$ meets two parts. For each external $y$, put
$z=z_a(y)$ and choose $x\in E_a$ with $\alpha(x)\ne\alpha(z)$.
The two inputs $(x,y)$ and $(z,z)$ give the same output. Since
disequality of parts is preserved and the first entries are in
different parts, we must have $\alpha(y)=\alpha(z)$.

By the covering property, external tuples also meet two parts.
Choose an external $d\in V(D)^l$. We can find $x\in E_a$ and an
external $y$ both in parts different from that of $d$. Then
$(x,d)$ and $(d,y)$ differ in part in both coordinates, but the
outputs $h(x,d)=z_a(d)$ and $h(d,y)=d$ are in the same part by
the preceding argument. This contradiction proves part~1.

For part~2 we prove a stronger assertion by induction on $l$.
If an irreflexive symmetric relation $R$ is preserved by $h$, then
either $R\subseteq R_l$ or its graph can be colored with $N^l-1$
colors. In the first case $p_l$ itself is a proper coloring,
so a clique attaining the bound must meet each fiber exactly once.
This also settles the clique question for nonsymmetric relations,
since $R\cap R^{-1}$ has the same cliques and is still preserved
by the operation.

Suppose then that $R$ has an edge inside $E_a$. The labels no
longer give a proper coloring, but this edge will force whole
classes of other tuples to be independent. To find these classes,
choose a smallest set $I\subseteq[l]$ such that no edge inside
$E_a$ has endpoints agreeing on $I$. The full set works by
irreflexivity, and $m=|I|\ge 1$.

For each label pattern $b\ne a|_I$ the class of tuples $y$ with
$p_l(y)|_I=b$ is independent. Indeed, if $y,y'$ were adjacent in
that class, let
\[
                    I'=\{j\in I:b_j=a_j\}.
\]
This is a proper subset of the chosen set, so minimality gives
an edge $xx'$ inside $E_a$ agreeing on $I'$. The outputs
$h(x,y),h(x',y')$ are adjacent and still lie in $E_a$. For
$j\in I'$ the labels match and $x_j=x'_j$, so
$h(x_j,y_j)=x_j=x'_j=h(x'_j,y'_j)$. For $j\in I\setminus I'$
the same two distinct labels $a_j,b_j$ determine both values.
Thus the outputs agree on $I$, a contradiction.

If $m<l$, give these independent classes $N^m-1$ colors. The
remaining class, with pattern $a|_I$, has at most $(N-1)^m$
possible vertex tuples on $I$, since each label has at most $N-1$
representatives. Fixing those vertices leaves a graph on the
other $l-m$ positions, still preserved by $h$ by idempotence.
By induction we may give each such graph its own palette of at
most $N^{l-m}$ colors. The total number used is at most
\[
        N^m-1+(N-1)^m N^{l-m}
             \le N^m-1+(N-1)N^{l-1}\le N^l-1 .
\]

When $m=l$, which includes the base case, there are no further
positions on which to use induction. Instead we reuse colors.
Give each fiber other than $E_a$ its own color. For each
$z\in E_a$ having a neighbor $x\in E_a$, choose an external $y$
with $z_a(y)=z$.
The entire fiber of $y$ has no edge to $E_a$, since an edge
$y'w$ with $p_l(y')=p_l(y)$ and $w\in E_a$ would combine with
$xz$ to give $h(x,y')=z=h(z,w)$, a loop. Thus $z$ may reuse the
color of that fiber. Distinct such $z$ receive distinct colors
since $z_a(y)$ depends only on $p_l(y)$. Any isolated vertices
of the graph induced on $E_a$ may reuse one of the same colors,
as there is at least one edge there. This completes the coloring.
\end{proof}

The defining graph for $R_l$ gives an edge gadget with two ordered
tuples of terminals. To see how it implements a coloring constraint,
replace each edge of an input graph by a fresh copy of this gadget,
using one shared $l$-tuple per input vertex. This reduces
$N^l$-coloring to homomorphism to $H$. Indeed, the colors are the
label vectors. Given a proper coloring, we may choose arbitrary
representatives of these vectors at the input vertices and extend
independently over the gadgets. Conversely, every homomorphism
gives a proper coloring by reading the labels on each input tuple.

For fixed $H,l$ the output size is linear in the sum of the numbers
of input vertices and edges. A tree decomposition of width $w$
gives one of width at most $\max\{l(w+1),|H|^s\}-1$, where $s=|R_l|$.
In each bag we replace each vertex by its tuple. For every edge
there is a bag containing both endpoint tuples, to which we attach
one bag containing the entire gadget. The bags containing each
terminal thus remain connected. This bound concerns the specified
reduction. It does not determine the optimal running time for
homomorphism to $H$.

\section{Term operations and direct products}\label{sec:terms}

Can composition bring our witness closer to coordinate mixing
in a direct product? In a term built from $h$ and projections
without constants, we first replace each projection by the argument
it selects. The value of the resulting term has the label of its
leftmost variable. Along the path from that variable to the root, $h$
keeps its first input for equal labels. At the last step with
unequal labels, if any, the two labels determine the final value.

\begin{proposition}\label{prop:terms}
In arity $t\ge 1$ each term operation has a unique description by
an index $i$ and an ordered list $(j_1,\ldots,j_\ell)$ of distinct
indices other than $i$. Return $h(x_i,x_{j_a})$ for the first
entry of the list with $p(x_{j_a})\ne p(x_i)$, and return $x_i$
if there is none. All such operations occur. Their number is
\[
                     t!\sum_{b=0}^{t-1}\frac{1}{b!}.
\]
Exactly $t!$ depend on all $t$ inputs. Every nonprojection among
these operations generates $h$ by identification of variables.
\end{proposition}

\begin{proof}
A variable has the empty list. For $h(u,v)$ we prepend to the
list for $u$ the leftmost index of $v$, omitting $i$ and keeping
only the first occurrence of each index. Indeed, $p(h(x,y))=p(x)$,
equal labels give $x$, and for unequal labels only the labels
matter. Conversely, starting from $x_i$ and applying $h$ with the
listed variables in reverse order realizes every description.

Varying the input labels determines $i$ from the output label.
To recover the list, choose distinct survivors $z=(a,s)$ and
$z'=(a,s')$ in one group. For every first input in that group a
second input of label $s$ gives $z$, and one of label $s'$ gives
$z'$. Both labels occur in $H$, and neither equals $a$.

Initially all variables equal $z$. For $j\ne i$ we change only
$x_j$ to a vertex of label $s'$. The output changes from $z$ to
$z'$ exactly when $j$ is listed. Giving two listed variables
labels $s,s'$ and the others value $z$ recovers their relative order.
This proves uniqueness and shows that exactly the listed variables and $x_i$
are essential. Counting lists by length gives the stated sum,
with the full lists accounting for operations depending on every
variable. For a nonempty list, identifying all variables other
than $x_i$ with a single second variable gives $h$.
\end{proof}

In particular, the generated binary operations are the two
projections, $h$ and $h^{\mathrm{op}}(x,y)=h(y,x)$. The full
collection of generated operations is a minimal clone. It strictly
contains the projections, and adjoining any of its nonprojections
to the projections regenerates the whole collection.
This is case~(d) of L\'evai and P\'alfy's
classification~\cite[Theorem~5.2]{LP}. Indeed, writing $xy=h(x,y)$,
we have
$x(yx)=(xy)x=(xy)y=xy$, and $xu=x$ whenever the leftmost variable
of the term $u$ is $x$.

In a product, the row and column of a vertex under coordinate
mixing record precisely its first and second coordinates. This
suggests a way to recover a product from an idempotent binary
polymorphism $f$ of a graph $Y$. Write $R_x=f(x,\cdot)$ and
$C_x=f(\cdot,x)$ for its row and column at $x$.
Let $\mathcal{R}$ and $\mathcal{C}$ be the sets of distinct rows and
columns. The map
\[
       \iota\colon x\longmapsto (R_x,C_x)
\]
is injective. Indeed, if both profiles agree at $x$ and $y$, then
$x=f(x,x)=f(y,x)=f(y,y)=y$. Call the number of missing pairs the
\emph{row-column gap}
\[
                \delta(f)=|\mathcal{R}|\,|\mathcal{C}|-|Y|.
\]

Projecting each edge of $Y$ onto the two profile sets,
with loops retained, gives a graph on each set. Then $\iota$ is a homomorphism, and
\[
             s\colon (R_x,C_y)\longmapsto f(x,y)
\]
is well defined by equality of rows and columns. To see that $s$ is
a homomorphism, choose an edge $xx'$ witnessing a row edge and,
independently, an edge $yy'$ witnessing a column edge. The required
adjacency is precisely that of $f(x,y)$ and $f(x',y')$.
Since $s\circ\iota$ is the identity, $Y$ is isomorphic to a retract
of the product of its profile graphs.

The map $\iota$ is onto precisely when $\delta(f)=0$. In this case
$s$ is its inverse, so we have a product isomorphism. Equivalently,
$f$ satisfies the rectangular identity
\[
                   f(f(a,b),f(c,d))=f(a,d).
\]
Indeed, surjectivity gives $\iota(f(a,b))=(R_a,C_b)$, which implies
the identity. Conversely, setting $c=d$ gives $R_{f(a,b)}=R_a$,
and setting $a=b$ gives $C_{f(c,d)}=C_d$. Thus all pairs occur.
One row or one column would make $f$ a projection by idempotence,
so a nonprojection of gap zero yields a nontrivial factorization.

For our operation all rows are distinct. Different first labels
give different output labels. Within a label, a column of that
label returns the first input and thus distinguishes any two
vertices. Suppose $U_i\cap V(H)$ has at least two vertices.
On this set a column of label $i$ acts as the identity, whereas
a column of any other label is constant. Such groups therefore
give pairwise distinct columns, and any vertex of $D$ gives a
further column. Writing $c$ for the number of distinct columns,
we obtain
\[
           \delta(h)=|H|(c-1)=\delta(h^{\mathrm{op}})>0 ,
\]
since transposition exchanges rows and columns.

By Proposition~\ref{prop:terms}, binary term substitution cannot
strictly decrease the gap while preserving a nonprojection. Even
among all idempotent binary polymorphisms on $H$, the nonprojections
form a finite nonempty set. Their minimum gap is positive by direct
indecomposability, ruling out a universal strict descent argument.
We make no assertion that $h$ attains this minimum among all such
operations.

Two four-vertex examples illustrate the hypotheses. On the cycle
$0,1,2,3,0$, change the first projection only at $(0,1)$, giving it
value $2$. Since $0$ and $2$ have the same neighborhood, this
preserves adjacency. The table has four distinct rows, two distinct
columns and gap four, yet identifying the twins gives a proper
retraction.

On the path $0,1,2,3$, the idempotent table
$f(i,j)=2\lfloor i/2\rfloor+(j\bmod 2)$ has two distinct rows
and two distinct columns, so its gap is zero. But the adjacent
vertices $(1,0),(2,1)$ of the square map to $0,3$, which are
nonadjacent. The product argument requires edge preservation.

\section{Projectivity of a factor}\label{sec:factor}

Can one of our directly indecomposable cores occur as a factor
of a larger core? As the square of a triangle shows, a product
of cores can have a proper retract.

For a nontrivial core with prime factorization
$H_1\times\cdots\times H_m$, Ganian, Hamm, Korchemna, Okrasa and
Simonov~\cite[Conjecture~1]{GHKOS} ask for $H_i$-projectivity for
every $i$. In the connected case each factor is itself a nontrivial
core. With $W$ the product of the other factors, the condition
requires that for each $t\ge 2$ every homomorphism
$H_i^t\times W\to H_i$ taking $(x,\ldots,x,w)$ to $x$ for all
$x,w$ be a projection
onto one of the repeated factors. For a single prime factor their
convention takes $W$ to be the looped one-vertex graph, so
Theorem~\ref{thm:main} already gives a negative answer.

For several factors we must keep the product a core. Naserasr
and Pujol~\cite[Sections~4--6]{NP} construct families of digraphs
whose products are cores and study the passage to undirected graphs.
Their factors are cones over oriented graphs, with arcs in both
directions between the apex and each original vertex.
Here we prescribe one undirected factor in advance.

\begin{theorem}\label{thm:factor}
Every finite connected nonbipartite simple core $K$ admits a connected
directly indecomposable simple core $Y$ of arbitrarily large girth
and chromatic number such that $K\times Y$ is a core. Every
endomorphism of this product acts by an automorphism in each
coordinate separately.
The same $Y$ works simultaneously for any given finite family of
such graphs $K$.
\end{theorem}

We consider the two coordinate maps of an endomorphism separately.
For the map into $K$, the high chromatic number of $Y$ will force
the slices at two adjacent vertices to coincide.
For the other coordinate we arrange that the relation defined by
walks of a fixed odd length has a unique largest clique. The images
on this clique will determine all remaining images.

\begin{proof}
Connectivity, an odd detour and backtracking allow us to choose
an arbitrarily large odd $d\ge 3$ such that every ordered pair
in the prescribed factor, including equal vertices, is joined by
a walk of length $d$.

Let $A$ be a connected graph of girth greater than $d$ and of
arbitrarily large chromatic number. We require the latter to
exceed $|K|^{|K|}$, the number of self-maps of the vertex set of
the prescribed factor. The last paragraph of the proof of
Theorem~\ref{thm:odd} supplies such a graph by taking a component
of maximum chromatic number. For a finite family we choose $d$
large enough for every member and use the largest threshold.

Let $U$ be the disjoint union of $2d$ copies of $A$. We call its
vertices \emph{original}. To make them a clique in the walk
relation, we add a path between each unordered pair of distinct
original vertices not joined by a length-$d$ walk in $U$. Each
path has length $d$ and its own fresh internal vertices. The graph $Y$
is connected and has girth greater than $d$, since a cycle using
a new path must traverse it in full and return by another route.
It contains $A$.

A walk of length at most $d$ between original vertices either
traverses a whole new path or makes only excursions of even length
into the new paths. In the latter case we can remove the excursions
and restore the length in $U$ by backtracking. Thus for each added
path the only length-$d$ walk between its endpoints is that path.

The relation defined by walks of length $d$ is loopless by the
girth bound and parity. We claim that $V(U)$ is its unique largest
clique. It is a clique by construction. A clique containing an
internal vertex can have original vertices in at most two copies
of $A$, since after reaching either endpoint a walk has too
few steps left to traverse another new path.

To count the internal vertices of such a clique, group them by
distance $j\in\{1,\ldots,(d-1)/2\}$ from the nearer endpoint of
their path. At fixed $j$, two distinct vertices on the same path
have different nearer endpoints, each the farther endpoint of the
other. For
vertices on distinct paths consider the first and last original
vertices on a length-$d$ walk between them. These are endpoints of
the respective paths. Backtracking before the first or after the
last costs an even number of extra steps. There are three cases.
Reaching both farther endpoints would already take too many steps.
Using one nearer and one farther takes all $d$ steps, so those
endpoints must coincide. Using both nearer endpoints leaves an
odd number of steps at most $d-2j$, too few to change copies of
$A$ or to form an odd closed walk. In this case the two endpoints
are distinct and in the same copy.

Consequently the nearer endpoints at depth $j$ are all distinct.
Whenever two of them are in different copies of $A$, the farther
endpoint of one path equals the nearer endpoint of the other.
Choose one representative for each of the $b$ copies containing
nearer endpoints at this depth. Each representative's farther
endpoint can account for at most one other representative, yet
every pair must be accounted for. Hence $\binom{b}{2}\le b$ and
$b\le 3$. Counting the original vertices and the internal vertices
at each depth, we obtain the upper bound
\[
          \bigl(2+3(d-1)/2\bigr)|A|<2d|A|=|U|,
\]
which proves the claim.

Now let $f\colon K\times Y\to Y$ be a homomorphism. For distinct
original vertices $u,v$, every point of $V(K)\times\{u\}$ is joined
to every point of $V(K)\times\{v\}$ by a length-$d$ walk. Choosing
one image from each original fiber therefore gives a clique of
size $|U|$ in the walk relation. By uniqueness every choice gives
$V(U)$. If we vary the choice in just one fiber, its image must
stay the same, since all the other images are fixed.

The resulting permutation is an automorphism of $U$, since each
edge lifts to an edge of the product. It permutes the pairs
requiring new paths. Following each such path simultaneously with
a walk in $K$ forces all internal images by uniqueness of the
length-$d$ walk between the image endpoints. Every vertex of $K$
can occur at any prescribed step by alternating along an incident
edge. Thus $f$ is projection onto $Y$ followed by an automorphism.

For the other coordinate, let $f\colon K\times Y\to K$ be a
homomorphism. Regard the maps $x\mapsto f(x,y)$ as colors on the
vertices of $Y$. There are fewer possible maps than the chromatic
number of $Y$, so two adjacent vertices give the same map. Their
common map preserves edges of $K$ and hence is an automorphism.

At every neighboring vertex the map must be the same. Indeed,
after undoing the automorphism, the value at each $x$ must be
adjacent to all of $N_K(x)$, and any choice other than $x$ would
give a fold. Connectivity propagates the equality. This proves
the assertion about endomorphisms, so the product is a core. Both
factors are cores as well, since a noninjective endomorphism of
either would extend to the product. Finally $Y$ is nonbipartite
and has a vertex of degree two on a path between distinct copies,
which excludes a nontrivial product by the degree argument in
Section~\ref{sec:odd}.
\end{proof}

Starting with a core $H$ from Section~\ref{sec:choice}, we apply
Theorem~\ref{thm:factor} repeatedly. The products remain connected
and nonbipartite, since walks of every sufficiently large length
join any two vertices in each factor. For each $m\ge 1$ this gives
a core with $m$ prime factors, one of them $H$. Combining a vertex
of degree five with one of degree two in each new factor gives
degree $5\cdot 2^{m-1}$. Counting multiplicities, this integer has
as many prime divisors as there are factors. No decomposition can
have more nontrivial factors, since degrees multiply and each
nontrivial factor has minimum degree at least two.

The core fails $H$-projectivity since we can use $h$ on two copies
of $H$ and ignore all other factors. This refutes the structural
conjecture in~\cite{GHKOS}. It does not refute a running-time lower
bound.

\section{Remarks and scope}\label{sec:scope}

The construction allows any number of factors. It leaves open
the least order of a counterexample to Conjecture~1 of Okrasa
and Rz\k{a}\.zewski.

\subsection{Small orders and stronger projectivity conditions}

Baril, Couceiro and Lagerkvist~\cite[Theorems~23 and~35]{BCL}
establish Conjecture~1 through order seven. We use their arXiv
numbering. The classification in Zenodo 25661784~\cite{seven} also
covers cores of order at most seven. The lower endpoints in
Section~\ref{sec:choice} apply only to the two examples there and
give no lower bound on the order of a smallest counterexample.

Conjecture~2 of~\cite{OR21} asks whether every projective core is
truly projective. A graph $Y$ of order at least three is
\emph{truly projective} if, for every $t\ge 2$ and every connected
core $W$ incomparable with $Y$ under homomorphisms, each homomorphism
$f\colon Y^t\times W\to Y$ satisfying $f(x,\ldots,x,w)=x$ for all
$x,w$ is a projection. Strong projectivity imposes this condition for
all connected auxiliary graphs of order at least two.

Our cores are nonprojective, so they do not meet the premise of
Conjecture~2. They also lie outside the hypotheses of Larose's
positive results for square-free and
primitive graphs~\cite[Theorems~3.2 and~3.9]{Larose}. Both chains
contain four-cycles. In both cases $V(D)$ is invariant under all
automorphisms by the arguments in Sections~\ref{sec:core}
and~\ref{sec:odd}. This proper subset and its complement form a
nontrivial invariant partition.

\subsection{The binary test}\label{sec:binary}

A single binary witness disproves projectivity. In the proof of
Proposition~\ref{prop:labels} we used the converse test of Larose
and Tardif~\cite[Theorem~1.1]{LT01}, also stated
in~\cite[Theorem~12]{OR21}, to reduce the projectivity of complete
graphs of order at least three to the binary case. We give the
argument for connected simple cores, since it will also let us
compare all three notions on one finite graph.

Suppose $Y$ is such a core of order at least three and all its
idempotent binary polymorphisms are projections. A bipartition
would map $Y$ onto an edge. Also, $N_Y(v)\subseteq N_Y(w)$ for
distinct $v,w$ would allow the endomorphism moving $v$ to $w$ and
fixing all other vertices. Thus $Y$ is nonbipartite and its open
neighborhoods are incomparable. Walks of any sufficiently large
length connect any prescribed pair of vertices. Indeed a detour
around an odd cycle changes parity, and backtracking adds two steps.

If an idempotent polymorphism other than a projection exists, let
$f$ be one of least arity $t$. Then $t\ge 3$. For any argument
$i$, identifying all the others gives a binary projection. We
claim that if it returns argument $i$, then $f$ itself must be
projection $i$.

Indeed, a disagreement between an entry and the output can be
maintained along a walk. Suppose the entry $v$ at position $i$
differs from the output $w$. Incomparability gives a neighbor of
$v$ outside $N_Y(w)$. Whatever neighbors we choose in the other
positions, the next output must be adjacent to $w$, so the
disagreement persists. The other entries can follow walks of a
common length to a single vertex. Maintaining the disagreement
at every step would then contradict the assumed binary projection.
Thus for our nonprojection every such identification returns the
common value of the other arguments.

For $t\ge 4$, identifying the first two arguments gives a projection
by minimality. It must project to the identified pair, since any
other projected argument could be separated as above. Identifying
the third and fourth arguments likewise forces projection to that
pair. On a tuple in which the two pairs have different values these
requirements are incompatible. For $t=3$ the required operation is
a majority, returning the repeated value whenever two entries agree.

To exclude a majority, let $g$ be the length of a shortest odd
cycle and consider the relation of being joined by a walk of
length exactly $g-2$. The relation is loopless, since a shorter
odd closed walk would contain a shorter odd cycle. The cycle
vertices form a clique in this relation by taking the odd arc
between each pair and backtracking as needed. The operation
preserves the relation by acting along simultaneous walks.

Take three distinct vertices of a maximum clique in the relation.
For every clique vertex $w$,
at least two of the three positions differ from $w$. A neighboring
triple can use $w$ in those two positions and a clique neighbor of
the remaining entry in the third. A majority would make the output
on the original triple adjacent to every member of the maximum
clique, a contradiction. This proves the binary test in this setting.

For true and strong projectivity we also have an auxiliary graph.
In the binary case, fixing its vertex gives an idempotent function
of two variables. Adjacent vertices constrain the two functions
jointly. Following Larose~\cite[Lemma~2.2 and Theorem~2.3]{Larose},
let $Q(Y)$ be the graph of idempotent binary functions on $V(Y)$
with the two projections deleted. Its vertices need not preserve
edges. Two functions $u,v$, possibly with $u=v$, are adjacent if
\[
      u(a,b)\sim_Y v(c,d)
      \quad\text{whenever }a\sim_Y c\text{ and }b\sim_Y d .
\]

\begin{proposition}\label{prop:test}
For a connected simple core $Y$ of order at least three, projectivity,
true projectivity and strong projectivity are equivalent, respectively,
to the following three conditions on $Q(Y)$.
\begin{enumerate}
\item it has no loops,
\item it admits a homomorphism to $Y$,
\item it has no edges, including loops.
\end{enumerate}
\end{proposition}

\begin{proof}
The loops correspond exactly to the binary idempotent polymorphisms
other than projections, giving the first assertion by the binary
test. For the others, let $W$ be connected of order at least two.
Among counterexamples $Y^t\times W\to Y$ with the prescribed
diagonal, minimize $t$ with $W$ fixed. The preceding reduction
still works. During the disagreement argument the extra entry can
follow any walk in $W$ of the required length. The two competing
identifications are unchanged. In the majority argument we fix
the extra entry at the original triple and let it walk $g-2$ steps
to the neighboring triple. There the repeated value is returned
independently of the endpoint in $W$.

Before deletion a projection has only itself as a neighbor, by
incomparability of open neighborhoods. By connectivity, if one
slice at a vertex of $W$ is a projection, every slice is that same
projection. Thus a binary counterexample gives a homomorphism
$W\to Q(Y)$ by taking slices, and conversely such a homomorphism
specifies a compatible slice at every vertex of $W$. Taking
$W=K_2$ detects any edge, including a loop, giving the strong test.

If $Q(Y)\to Y$, no incomparable $W$ can map to $Q(Y)$, which
proves true projectivity. Conversely, suppose $Y$ is truly
projective. Theorem~\ref{thm:factor} gives an incomparable
connected core, since a map in either direction between the
factors would collapse their product onto a proper subgraph.
Ignoring that auxiliary factor shows that our core is projective,
so $Q(Y)$ is loopless. Moreover $Y$ cannot map to $Q(Y)$. Such
a map $z\mapsto u_z$ would make
$(x,y,z)\mapsto u_z(x,y)$ an idempotent ternary polymorphism of
$Y$. It cannot project to $z$ by idempotence of each $u_z$, or
to $x$ or $y$ by deletion of the projections.

If a component of $Q(Y)$ fails to map to $Y$, its core is therefore
incomparable with $Y$. Its inclusion in $Q(Y)$ supplies a forbidden
auxiliary graph. Hence all components map to $Y$.
\end{proof}

In particular, Conjecture~2 of~\cite{OR21} asks whether the first
condition in Proposition~\ref{prop:test} implies the second.

\subsection{The separate question about products of cores}

Theorem~\ref{thm:factor} gives a choice of second factor.
Conjecture~3 of~\cite{OR21} asks whether the product of \emph{any}
two connected, directly indecomposable cores with no homomorphism
in either direction is a core. Le~\cite{pin} disproves this by
adjoining a vertex to a product and taking a core. A product that
fails to be a core cannot itself disprove Conjecture~1. In Le's
specialization to the Gr\"otzsch graph we show that even the core
of the product is decomposable.

Let $M$ denote the eleven-vertex Gr\"otzsch graph. Besides a
five-cycle, $M$ has an independent set of five copies of the cycle
vertices, each joined to the two original neighbors of its vertex,
and a final vertex adjacent exactly to the copies.

Let $P=M\times K_3$. Extending $P$ by a vertex $z$ adjacent
exactly to the three vertices $(w,i)$ for a fixed $w\in V(M)$
gives a graph $B_0$. For any neighbor $v$ of $w$, the first
projection extends to a homomorphism $b\colon B_0\to M$ with
$b(u,i)=u$ and $b(z)=v$. The maps
\[
\begin{aligned}
  P &\longrightarrow B_0\times K_3, & (u,i)&\longmapsto ((u,i),i),\\
  B_0\times K_3 &\longrightarrow P, & (x,j)&\longmapsto (b(x),j)
\end{aligned}
\]
are homomorphisms whose composite on $P$ is the identity. For any
core retract $B$ of $B_0$, applying the retraction in the first
coordinate of the forward map and restricting the reverse map still
gives homomorphisms both ways between $P$ and $B\times K_3$.
Their cores are isomorphic, since the induced maps between cores
compose in either order to automorphisms.

In fact $B_0$ and $P$ are both cores. Thus we may take $B=B_0$,
and $B\times K_3$ retracts from $102$ vertices onto a decomposable
core of order $33$. We again consider one coordinate at a time.

Write $a_i$ for the cycle vertices, $b_i$ for their copies
(indices modulo five), and $t$ for the last vertex of $M$. This
triangle-free graph has a walk of length three between any two
distinct vertices, as in~\cite[Theorem~20]{BCL}. Adjacent pairs
allow backtracking, and the five-cycle handles pairs of original
vertices. Up to reversal and symmetry, the remaining walks are
\[
\begin{array}{ll}
 a_i\,b_{i+1}\,t\,b_j, & t\,b_{i+2}\,a_{i+1}\,a_i,\\
 b_i\,a_{i+1}\,a_{i+2}\,b_{i+1}, &
 b_i\,a_{i-1}\,a_{i+3}\,b_{i+2}.
\end{array}
\]
In $K_3$ such walks exist even between equal vertices. Thus a map
$P\to M$ preserving edges must have disjoint images on distinct
fibers of the projection onto $M$, since $M$ has no closed walk of
length three. All eleven images must be singletons. The resulting
permutation of $M$ preserves adjacency and is an automorphism.
There are ten choices, since degrees distinguish the three layers
and the action on the five-cycle determines the rest.

For the other coordinate, consider a three-coloring of $P$. A
fiber using all three colors forces the same ordered triple on
every neighboring fiber, since each vertex there sees the other
two colors. By connectivity the triple is the same on all fibers.
Otherwise every fiber has a repeated color, forbidden throughout
each neighboring fiber. These repeated colors would three-color
$M$. In such a coloring each original vertex sharing the color
of $t$ could be recolored with the color of its copy. This would
two-color the five-cycle, a contradiction. Thus the six maps $P\to K_3$
are also projections
followed by automorphisms. Pairing the maps gives exactly $60$
endomorphisms of $P$, all bijective.

Finally, for any endomorphism $e$ of $B_0$, the map $b\circ e|_P$
is the first projection followed by an automorphism. No vertex of
$P$ can map to $z$, since its neighbors in $P$ have at least two distinct
first coordinates, whereas $b$ is constant on the neighbors of $z$.
Hence $e|_P$ is an automorphism of $P$. Nor can $e(z)$ lie in $P$,
as this would three-color $B_0$ although the neighbors of $z$ use
all three colors. So $B_0$ is a core. It is connected, triangle-free,
not three-colorable, and directly indecomposable by the degree of $z$.
In particular the two factors are incomparable.

\subsection{Checks on the construction}

The proofs of Theorems~\ref{thm:main}--\ref{thm:factor} are
self-contained. They use no computer classification, unrefereed
preprint, complexity hypothesis or conjecture about products of cores.

The companion program \texttt{verify.py} checks small graphs,
retractions, operation tables and the exact arithmetic of the
finite bounds. In its homomorphism searches it discards a possible
image only if some neighbor has no compatible image left. It then
branches over every remaining value at an unresolved vertex and
checks complete maps directly. For binary operations the search fixes
the diagonal.
For the exposure argument it tests $27{,}648$ choices of exterior
edges and assignments, each with all eight completions on three
indices. It also checks short chains of odd cycles and tests term
operations and tuple colorings on a four-element subalgebra. It
does not enumerate the graphs specified in Section~\ref{sec:choice}.

\section*{Formalization}
The accompanying Lean 4 development proves the numbered theorems,
lemmas and propositions. It includes the section bound and the two
finite parameter choices. For Theorem~\ref{thm:odd} it bounds the cost
of isolating all vertices in small dense sets. For
Theorem~\ref{thm:factor} it uses a partner covered by shortest odd
cycles. The two examples in Section~\ref{sec:choice} are specified by
finite minimization.
The iteration after Theorem~\ref{thm:factor} and the unnumbered
examples remain arguments in the text. The finite checks in
\texttt{verify.py} are separate from the proofs.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}